\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Pair}{\mathrm{Pair}}
\newcommand{\Rlim}{\mathbf R\!\varprojlim}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\BB}{\mathcal B}
\newcommand{\val}[1]{[\![#1]\!]}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Reverse transitivity fails for Koszul-regular immersions, and graded Koszul regularity lifts along complete filtrations but not separated ones}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
A sequence is Koszul-regular if its Koszul complex is acyclic in positive degrees (Berthelot, SGA~6). Reverse
transitivity fails for Koszul-regular immersions: a non-Noetherian local ring has ideals $I\subset J$ such that $J$
and $J/I$ are Koszul-regular and the conormal sequence is split exact, while $I$ is not Koszul-regular. A sequence
that is Koszul-regular on the associated graded module of a filtered module need not be Koszul-regular on the
module, even for a finite module over a Noetherian ring with a separated filtration; it is when the filtration is
complete. For an ideal of an $\FF_p$-algebra generated by a Koszul-regular sequence of length $r$, a relative
divided-power envelope equals the absolute one as soon as the comparison map is injective on the graded pieces of
weight at most $r(p-1)$, and no smaller weight suffices, even for a regular sequence in a Noetherian ring. For a
quasiregular ideal of a ring object in any Grothendieck topos, the associated graded algebra of the divided-power
envelope is the divided-power algebra of the conormal module, as Mao proved for rings.
\end{abstract}

\section{Introduction}

\subsection{Regular sequences over arbitrary rings, and Grothendieck's postscript}

Let $R$ be a Noetherian local ring and $f=(f_1,\ldots,f_r)$ a sequence in its maximal ideal. Then three
conditions are equivalent: $f$ is a regular sequence; the Koszul complex $K_R(f)$ is a resolution of $R/(f)$;
and the associated graded ring of $I=(f)$ is the polynomial ring over $R/I$ on the classes of the $f_i$. Over an
arbitrary ring these conditions come apart. Whether a sequence is regular then depends on the order of its terms,
even in a local ring, and the properties that make regular immersions useful (independence of the chosen
generators, descent, transitivity) fail for regular sequences or need Noetherian hypotheses. In Expos\'e~VII of SGA~6,
Berthelot therefore called a sequence \emph{Koszul-regular} when its Koszul complex has no homology in positive
degrees, defined regular immersions as those locally cut out by such sequences, and proved that the notion is
independent of the generators and stable under flat base change, fpqc descent and composition
\citep[VII, 1.1--1.7]{SGA6VII}.

The change is anticipated in an unsigned, undated postscript in Grothendieck's papers (Montpellier archive,
cote~23, scans~053--054; its first-person references to his seminar suggest that he wrote it). The postscript
proposes to define regular immersions by the vanishing of positive Koszul homology, records that Berthelot had
checked a transitivity statement, and predicts that the criteria of EGA would carry over with Koszul regularity in
place of ordinary regularity. Two of these predictions are not settled by EGA or SGA~6: transitivity in the reverse
direction, and EGA's lifting criterion from the associated graded module of a filtered module
\citep[$0_{\mathrm{IV}}$, 15.1.19]{EGAIVone}. Theorems~\ref{thm-transitivity} and~\ref{thm-filtered} settle them.
The second half of the paper asks what Koszul regularity of an ideal says about its divided-power envelope, the
basic local object of Berthelot's crystalline cohomology (Theorems~\ref{thm-absolute}--\ref{thm-sharpness}).

\subsection{Transitivity and filtered lifting}

For ideals $I\subset J$ of a ring $R$, the conormal sequence is
\begin{equation}\label{eq-conormal-sequence}
 0\longrightarrow I/IJ\longrightarrow J/J^2\longrightarrow J/(I+J^2)\longrightarrow0;
\end{equation}
its first map need not be injective in general. If $I$ is Koszul-regular in $R$ and $J/I$ is Koszul-regular in
$R/I$, then $J$ is Koszul-regular and~\eqref{eq-conormal-sequence} is locally split exact; and if $I$ and $J$ are
Koszul-regular and~\eqref{eq-conormal-sequence} is split exact, then $J/I$ is Koszul-regular in $R/I$. Both hold
without Noetherian hypotheses \citep[VII, Proposition~1.7(i)--(ii)]{SGA6VII}. The third direction, recovering $I$
from $J$ and $J/I$, is proved there for Noetherian rings \citep[VII, Proposition~1.7(iii)]{SGA6VII}.

\begin{maintheorem}[Reverse transitivity fails]\label{thm-transitivity}
Let $k$ be a field, $D=k[x,y]_{(x,y)}$, and let $V=k(x)$ be a $D$-module through $y\mapsto0$. Let $R=D\ltimes V$
be the trivial extension, with $(a,v)(b,w)=(ab,aw+bv)$, and write $x,y$ for $(x,0),(y,0)$. Then $R$ is local,
$(x,y)$ is a regular sequence, and $(y,x)$ is Koszul-regular but not regular. For $I=(y)$ and $J=(x,y)$, the ideals
$J\subset R$ and $J/I\subset R/I$ are Koszul-regular and~\eqref{eq-conormal-sequence} is split exact, but
$I\subset R$ is not Koszul-regular.
\end{maintheorem}

The ring is built so that one square-zero ideal, $0\oplus V$, is seen by $y$ and not by $x$. Since $x$ acts
invertibly on $V$, the ideal $xR$ contains $0\oplus V$, so dividing by $x$ first removes it and $(x,y)$ is regular.
Since $y$ acts on $V$ by zero, $y$ kills $0\oplus V$ and is a zero-divisor. Koszul regularity does not depend on
the order, so $(y,x)$ is Koszul-regular; the ideal $(y)$ alone is not, because its conormal module is killed by
$0\oplus V$, which a free module would not allow. The example needs a non-Noetherian ring: $V$ is not finitely
generated, and if it were, Nakayama's lemma and $xV=V$ would force $V=0$. Proposition~\ref{prop-finite-prefix}
shows that this Nakayama step is the only obstruction for sequences in a local ring.

For a module $M$ with a descending filtration $M=F_0M\supset F_1M\supset\cdots$ by submodules, write
$\gr_FM=\bigoplus_nF_nM/F_{n+1}M$. The filtration is \emph{separated} if $\bigcap_nF_nM=0$, and \emph{complete}
if moreover $M\to\varprojlim_nM/F_nM$ is an isomorphism. EGA proves that a sequence which is regular on $\gr_FM$
is regular on $M$, for separated filtrations whose quotient filtrations stay separated \citep[$0_{\mathrm{IV}}$,
15.1.19]{EGAIVone}.

\begin{maintheorem}[Filtered lifting needs completeness]\label{thm-filtered}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Let $A=k[s,t]$, $M=A/(s)\oplus A$ and $f=(s,1-t)$, and filter $M$ by $F_0M=M$ and $F_nM=t^n(A/(s))\oplus0$
for $n\geq1$. The filtrations of $M$ and of $M/sM$ are separated, and $f$ is Koszul-regular on $\gr_FM$, with
$H_0(K_A(f)\otimes_A\gr_FM)\simeq k\ne0$. Nevertheless $H_1(K_A(f)\otimes_AM)\simeq k\ne0$.
\item Let $R$ be any ring, $M$ an $R$-module with a complete separated descending filtration by submodules with
$F_0M=M$, and $f$ any finite sequence in $R$. If $f$ is Koszul-regular on $\gr_FM$, it is Koszul-regular on $M$.
\end{enumerate}
\end{maintheorem}

So the prediction fails, even for a finite module over a polynomial ring in two variables, while EGA's printed
criterion, which assumes ordinary regularity on $\gr_FM$, is unaffected. The reason is visible in~(i): $1-t$ acts
as the identity on every graded piece of a $t$-adic filtration of $k[t]$, so on $\gr_FM$ the sequence is
Koszul-regular for a reason that does not lift to $M$, where $1-t$ is not a unit. For ordinary regularity a
nonzerodivisor on $\gr_FM$ is a nonzerodivisor on $M$ by looking at initial forms; Koszul regularity concerns
homology, and lifting homology needs convergence. Part~(ii) supplies it: for a complete filtration the spectral
sequence of the filtered Koszul complex converges, by the complete convergence theorem
\citep[Theorem~5.5.10]{Weibel1994}.

\subsection{Divided-power envelopes}

Let $A$ be a ring, $I\subset A$ an ideal, $B=A/I$ and $M=I/I^2$. The absolute divided-power envelope
$(D,J,\gamma)$ of $(A,I)$ is the universal ring with an ideal carrying divided powers under $(A,I)$; it carries
the divided-power filtration $F^nD=J^{[n]}$, and there is a canonical surjection
\[
 c_{A,I}:\Gamma_B(M)\longrightarrow\gr_FD
\]
from the divided-power algebra of the conormal module (Section~\ref{sec-pd}). Illusie asked when $c_{A,I}$ is an
isomorphism. Mao answered this for rings: it is an isomorphism when $I$ is \emph{quasiregular} in Quillen's sense,
that is, $M$ is flat over $B$ and the canonical map $\bigwedge_BM\to\Tor^A_*(B,B)$ is an isomorphism
\citep[\S3.5, Proposition~3.98]{Mao2024}. An ideal generated by a Koszul-regular sequence is quasiregular
(Proposition~\ref{prop-known-koszul}).

\begin{maintheorem}[The absolute comparison over a topos]\label{thm-absolute}
Let $I$ be a quasiregular ideal of a ring object $A$ in a Grothendieck topos. Then $c_{A,I}$ is an isomorphism of
graded $B$-algebras, and $\Gamma_B^n(M)$ and $F^nD/F^{n+1}D$ are flat over $B$ for every $n\geq0$.
\end{maintheorem}

A topos need not have enough points, so Mao's theorem cannot be applied stalk by stalk. Instead we pull back along
Barr's surjection from a Boolean topos \citep[Theorem~4.1]{Barr1974}, read sheaves there as sets in a
Boolean-valued model of set theory, where Mao's theorem holds by transfer, and return by conservativity
(Section~\ref{sec-topos}).

Now fix a base: a ring $\Lambda$ with an ideal $H$ carrying divided powers $\delta$, and a ring map
$\lambda:\Lambda\to A$ with $\lambda(H)\subset I$. The \emph{relative} envelope $D_{\mathrm{rel}}$ has the
universal property of $D$ with one more requirement: the composite from $\Lambda$ must preserve the given divided
powers. It is a quotient of the absolute envelope, $q:D\to D_{\mathrm{rel}}$, and $q$ is an isomorphism exactly
when the absolute envelope already respects $\delta$. This is decided by the graded pieces of $q$, and a priori all
of them are needed.

\begin{maintheorem}[Finite detection]\label{thm-detection}
Let $A$ be an $\FF_p$-algebra and $I=(x_1,\ldots,x_r)$ for a Koszul-regular sequence of length $r\geq1$, and put
$N=r(p-1)$. For every base as above the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $\gr^n(q)$ is injective for $1\leq n\leq N$;
\item for every local section $h$ of $H$ and every $n>0$, $\gamma_n(\lambda(h))=\lambda(\delta_n(h))$ in $D$,
where $\lambda(h)$ also denotes the image of $\lambda(h)$ in $D$;
\item $q$ is an isomorphism of divided-power pairs.
\end{enumerate}
The same holds for ring objects in a Grothendieck topos when $I$ is locally generated by such a sequence of length
at most $r$. No finiteness is assumed of the rings, the base ideal or the envelopes.
\end{maintheorem}

\begin{maintheorem}[The bound is attained]\label{thm-sharpness}
Fix a prime $p$, a length $r\geq1$ and integers $1\leq d_i<p$. Put $T=\FF_p[e,z]/(e,z)^2$,
$A=\Lambda=T[x_1,\ldots,x_r]$, $I=(x_1,\ldots,x_r)$ and $w=\prod_ix_i^{d_i}$. There are divided powers on the
ideal $H=w(e,z)$, with $H^{[p+1]}=0$, for which the relative graded algebra is the free divided-power $T$-algebra
on $x_1,\ldots,x_r$ modulo the homogeneous ideal $(zw)$. In multidegree $\alpha\in\mathbf N^r$ the coefficient of
the divided monomial in this quotient is
\[
 \begin{cases}
   T/(z),&\text{if }(\alpha_i\bmod p)\geq d_i\text{ for every }i,\\
   T,&\text{otherwise},
 \end{cases}
\]
with residues in $\{0,\ldots,p-1\}$. The first loss occurs in total weight $\sum_id_i$. In particular $r(p-1)$ is
the smallest bound for which Theorem~\ref{thm-detection} holds, even when the base map is the identity, the base
filtration is nilpotent, $A$ is Noetherian and the sequence is regular.
\end{maintheorem}

The bound comes from one observation. In characteristic $p$ every $x_i^p=p!\,\gamma_p(x_i)$ is zero in the
envelope, so the image of $A$ in $D$ is the truncated ring $A/(x_1^p,\ldots,x_r^p)$. Its ideal-adic filtration
stops after weight $r(p-1)$, and it maps injectively to the envelope, because the factorials of exponents below
$p$ are units. The point that needs an argument is that every discrepancy $\gamma_n(\lambda(h))-\lambda(\delta_n(h))$
lies in this truncated ring. It does because divided powers force $h^p=p!\,\delta_p(h)=0$: writing
$\lambda(h)=\sum_ia_ix_i$ gives $\sum_ia_i^px_i^p=0$, and Koszul regularity of $(x_1^p,\ldots,x_r^p)$ puts every
$a_i^p$ into the ideal they generate. A nonzero discrepancy therefore has a nonzero leading term of weight at most
$r(p-1)$. For sharpness one prescribes a single Frobenius-semilinear operation on a square-zero ideal; the one
relation it imposes is $zw$, and the binomial coefficients of the divided-power algebra decide in which
multidegrees it kills something.

The whole compatibility obstruction is described in Proposition~\ref{prop-obstruction}: the relative envelope is
the quotient of $D$ by the smallest ideal stable under divided powers that contains the discrepancies, and for a
quasiregular ideal the relative graded algebra is $\Gamma_B(M)$ modulo the transported initial ideal of that
ideal.

\subsection{What is known and what is new}

Quillen's characterization of ideals locally generated by regular sequences
(Proposition~\ref{prop-quillen}), the comparison of Ext grade with Koszul grade (Proposition~\ref{prop-ext}),
Berthelot's permanence properties (Proposition~\ref{prop-permanence}), Mao's theorem
(Theorem~\ref{thm-mao-known}), the identities of divided powers and the complete convergence theorem are known,
and are cited with their locators; they appear here because the new statements are measured against them. New
here are the example of Theorem~\ref{thm-transitivity}, the example of Theorem~\ref{thm-filtered}(i) with the
application~(ii), the topos form of Theorem~\ref{thm-absolute}, Theorems~\ref{thm-detection}
and~\ref{thm-sharpness}, the description of the obstruction (Proposition~\ref{prop-obstruction},
Corollary~\ref{cor-discrepancy}), and the examples of Section~\ref{sec-cautions}. We make no priority claim for the
failure of permutation for ordinary sequences, for which the Stacks project gives a different local example
\citep[Tag~00LH]{Stacks}, nor for the complete-filtration method.

Neighbouring work. Magidson develops derived divided powers over a prescribed base; his Proposition~1.1.2 compares
derived de~Rham cohomology for a regular-sequence kernel \citep[\S4.3]{Magidson2024}. Park and \O{}stv\ae r study
when derived envelopes are discrete and torsion-free \citep[Propositions~4.1--4.2]{ParkOstvaer2025}. Lau proves
that the absolute envelope of a regular immersion of two schemes flat over a base is flat over that base
\citep[Proposition~A.1]{Lau2014}; in the examples of Theorem~\ref{thm-sharpness} the base map is the identity and
the quotient is not flat over the base. Flat base change of an existing envelope is a separate question
\citep[Tags~07HD, 07HE]{Stacks}. A preprint of \citet{Martin2026} studies splittings of the exterior map attached to
free summands of the conormal module, a neighbouring question: Proposition~\ref{prop-quillen} needs an isomorphism of
the whole canonical map. The characteristic-zero field descent in \citet{OpenAI2026Artinian} uses the permanence
principles of Proposition~\ref{prop-permanence} for graded Tor over a field; it does not touch the non-Noetherian
or filtered questions here.

Section~\ref{sec-known} fixes conventions and states the known criteria. Sections~\ref{sec-transitivity}
and~\ref{sec-filtered} prove Theorems~\ref{thm-transitivity} and~\ref{thm-filtered}.
Sections~\ref{sec-pd}--\ref{sec-relative} treat divided-power envelopes, Section~\ref{sec-cautions} gives two
examples that limit what the graded statements imply, and Section~\ref{sec-postscript} compares the postscript with
the published record.

\section{Conventions and the known criteria}\label{sec-known}

All rings are commutative with identity, and a \emph{finite} module is a finitely generated one. For
$f=(f_1,\ldots,f_r)$ in a ring $R$, the Koszul complex $K_R(f)$ is the exterior algebra on $R^r$, with $R^r$ in
homological degree one, $d(e_i)=f_i$, and the differential extended as a graded derivation. For an $R$-module $M$,
the sequence $f$ is \emph{$M$-Koszul-regular} if $H_q(K_R(f)\otimes_RM)=0$ for every $q>0$; it is \emph{$M$-regular}
(ordinary regularity) if each $f_i$ is injective on $M/(f_1,\ldots,f_{i-1})M$ and $M/(f)M\ne0$. With $I=(f)$ and
$\gr_IM=\bigoplus_nI^nM/I^{n+1}M$, the sequence is \emph{quasi-regular in the sense of EGA} if the map
$(M/IM)[T_1,\ldots,T_r]\to\gr_IM$, with $T_i$ acting through $f_i$, is an isomorphism.

For an ideal $I$ with $B=R/I$, the canonical map $\bigwedge_B(I/I^2)\to\Tor^R_*(B,B)$ extends the isomorphism
$I/I^2\simeq\Tor^R_1(B,B)$ multiplicatively. Following Quillen and Mao we call $I$ \emph{quasiregular} if $I/I^2$
is flat over $B$ and this map is an isomorphism \citep[Definition~8.4]{Quillen1968}. The two notions of
quasi-regularity are different; Proposition~\ref{prop-quillen} compares them in the Noetherian case. An ideal is
\emph{Koszul-regular} if it is locally generated by a finite Koszul-regular sequence, and a closed immersion is a
\emph{Koszul-regular immersion} if its ideal is Koszul-regular.

\begin{proposition}[Koszul regularity and quasi-regularity: known]\label{prop-known-koszul}
Let $R$ be a ring, $M$ an $R$-module and $I=(f_1,\ldots,f_r)$.
\begin{enumerate}[label=(\roman*)]
\item An $M$-regular sequence is $M$-Koszul-regular. If merely $H_1(K_R(f)\otimes_RM)=0$, then $f$ is
quasi-regular on $M$ in the sense of EGA.
\item If $f$ is Koszul-regular on $R$, then $I/I^2$ is free over $B=R/I$ on the classes of the $f_i$,
$\Sym_B(I/I^2)\to\gr_IR$ is an isomorphism, and $I$ is quasiregular.
\item For a finite nonzero module over a Noetherian local ring and a sequence in the maximal ideal, ordinary
regularity, Koszul regularity, the vanishing of $H_1$ and quasi-regularity in the sense of EGA are equivalent.
\end{enumerate}
\end{proposition}

Parts (i) and (iii) are Stacks, Tags 062F, 062I and 09CC \citep{Stacks}; the ring case of~(i) is also SGA~6, VII,
Proposition~1.3 \citep{SGA6VII}. For~(ii), the Koszul complex resolves $B$, so $\Tor^R_*(B,B)$ is the homology of
$K_R(f)\otimes_RB$, whose differentials vanish; this is $\bigwedge_BB^r$, and in degree one it identifies $I/I^2$
with $B^r$ on the classes of the generators. The canonical map is then the identity of $\bigwedge_BB^r$.

\begin{proposition}[Quillen's criterion and its local Ext form: known]\label{prop-quillen}
Let $R$ be Noetherian and $I\subset R$ an ideal. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $I/I^2$ is projective over $R/I$, and $\Sym_{R/I}(I/I^2)\to\gr_IR$ is an isomorphism;
\item $I/I^2$ is projective over $R/I$, and $\bigwedge_{R/I}(I/I^2)\to\Tor^R_*(R/I,R/I)$ is an isomorphism of
graded algebras;
\item for every prime $\mathfrak p\supset I$, the ideal $IR_{\mathfrak p}$ is generated by a regular sequence of
$R_{\mathfrak p}$.
\end{enumerate}
If $R$ is local, $I$ is proper and $f_1,\ldots,f_r$ minimally generate $I$, these conditions are also equivalent
to $K_R(f)$ resolving $R/I$, and to $\Ext_R^j(R/I,R)=0$ for $0\leq j<r$.
\end{proposition}

The equivalence of (i)--(iii) is Quillen's \citep[Definition~8.4 and Proposition~8.13]{Quillen1968}; his criterion
in fact needs only surjectivity of the exterior map in degree two, together with projectivity of the conormal
module. It is the Noetherian conormal characterization stated in Deligne's letter to Grothendieck of 17 October 1966
(Montpellier archive, cote~23, scan~063), to which we assign no new priority \citep{Deligne1966}.

\begin{proof}[Proof of the local clause]
In a local ring a minimal generating sequence of an ideal generated by a regular sequence is itself regular, since
generating sequences of the same length are interchangeable (Proposition~\ref{prop-permanence}(i)) and ordinary
and Koszul regularity agree here (Proposition~\ref{prop-known-koszul}(iii)). So its Koszul complex resolves $R/I$;
conversely, such a resolution makes the sequence Koszul-regular, hence regular. If the Ext groups vanish,
Proposition~\ref{prop-ext} with $M=R$ applies. Conversely, self-duality of the Koszul resolution identifies these
Ext groups with its positive homology, which is zero. The ideals $0$ and $R$ are covered by the empty sequence and
the conventions; the local clause concerns proper ideals only.
\end{proof}

\begin{proposition}[Ext vanishing for arbitrary coefficients: known]\label{prop-ext}
Let $R$ be any ring, $I=(f_1,\ldots,f_r)$ and $M$ any $R$-module. If $\Ext_R^j(R/I,M)=0$ for $0\leq j<r$, then $f$
is $M$-Koszul-regular and $(M/IM)[T_1,\ldots,T_r]\to\gr_IM$ is an isomorphism. If moreover $R$ is Noetherian local,
$I$ is proper and $M$ is finite and nonzero, then $f$ is $M$-regular.
\end{proposition}

\begin{proof}
Define the Ext grade of $I$ on $M$ as the least $j$ with $\Ext_R^j(R/I,M)\ne0$ and its Koszul grade as the least
$j$ with $H^j\Hom_R(K_R(f),M)\ne0$. Asgharzadeh and Tousi, with credit to Strooker, prove that the two grades agree
for every ring and every module \citep[arXiv v2, Definition~2.1 and Proposition~2.3(iii)]{AsgharzadehTousi2009}.
So the hypothesis kills $H^j\Hom_R(K_R(f),M)$ for $j<r$. The exterior pairing
$\bigwedge^jR^r\otimes\bigwedge^{r-j}R^r\to\bigwedge^rR^r\simeq R$ makes the Koszul complex self-dual, so that
$H^j\Hom_R(K_R(f),M)\simeq H_{r-j}(K_R(f)\otimes_RM)$, and this is the vanishing of positive Koszul homology. The
other two conclusions are Proposition~\ref{prop-known-koszul}; in the finite local case Nakayama's lemma gives
$M/IM\ne0$. Empty sequences, the zero module and the unit ideal need no separate treatment.
\end{proof}

This is the form, with arbitrary coefficients, of the auxiliary implication in Deligne's letter (scans~063--064),
which is stated there under Noetherian hypotheses; no coherence or minimality hypothesis is needed.

\begin{proposition}[Generators, descent and composition: known]\label{prop-permanence}
Let $R$ be a ring and $I$ an ideal generated by a Koszul-regular sequence of length $r$.
\begin{enumerate}[label=(\roman*)]
\item Every other generating sequence of $I$ of length $r$ is Koszul-regular; in particular so is every permutation.
\item For a flat map $R\to R'$, $M$-Koszul-regularity of a fixed sequence passes to $M\otimes_RR'$, and it descends
when the map is faithfully flat; $M$ is arbitrary.
\item Koszul-regularity of ideals and of immersions descends along fpqc coverings.
\item If $f$ generates $I$ and is Koszul-regular in $R$, and the images of $g=(g_1,\ldots,g_s)$ are Koszul-regular
in $R/I$, then $(f,g)$ is Koszul-regular in $R$. So compositions of Koszul-regular immersions are Koszul-regular,
and for $J=(f,g)$ the sequence~\eqref{eq-conormal-sequence} is locally split exact.
\end{enumerate}
\end{proposition}

These are SGA~6, VII, 1.4.2--1.5 and Proposition~1.7(i) \citep{SGA6VII}, and in the Stacks project Tags~066A
for~(i), 062H for the base-change identity in~(ii), 068N for faithfully flat descent of ideals, and 067Q and~063N
for~(iv) \citep{Stacks}. Faithfully flat descent in~(ii) follows from the base-change identity, since a module whose
faithfully flat base change vanishes is zero.

\begin{proposition}[The valid converse: known]\label{prop-converse}
Let $R$ be local and $I\subset J$ finitely generated proper ideals. If $I$ and $J$ are Koszul-regular
and~\eqref{eq-conormal-sequence} is split exact over $R/J$, then $J/I$ is Koszul-regular in $R/I$. The statement
holds locally for immersions without a Noetherian hypothesis.
\end{proposition}

This is SGA~6, VII, Proposition~1.7(ii), and Stacks, Tag~068Z(3), where finite generation is the local finite
presentation hypothesis \citep{SGA6VII,Stacks}. The remaining converse, recovering $I$ from $J/I$ and $J$, holds
for Noetherian rings at the points of $V(J)$ (SGA~6, VII, Proposition~1.7(iii); Stacks, Tag~0690) and fails in
general by Theorem~\ref{thm-transitivity}.

\section{Reverse transitivity}\label{sec-transitivity}

The proof of Theorem~\ref{thm-transitivity} is a direct computation in the trivial extension; the outline is in
the introduction.

\begin{proof}[Proof of Theorem~\ref{thm-transitivity}]
The $D$-module structure on $V=k(x)$ is well defined: a polynomial outside $(x,y)$ has nonzero constant term, so
setting $y=0$ gives a nonzero polynomial in $x$, which is invertible in $k(x)$. On $V$, multiplication by $x$ is
bijective and multiplication by $y$ is zero.

An element $(a,v)$ of $R$ is a unit exactly when $a$ is a unit of $D$: projection to $D$ gives necessity, and
$(a^{-1},-a^{-2}v)$ is an inverse otherwise. So $R$ is local, with maximal ideal $(x,y)D\oplus V$ and residue
field $k$. Multiplication by $x$ is injective on $D$ and on $V$, and $xV=V$, so
\[
 R/xR\simeq D/xD\simeq k[y]_{(y)},
\]
on which $y$ is a nonzerodivisor with quotient $k$. Hence $(x,y)$ is regular. Permuting the exterior basis
identifies its Koszul complex with that of $(y,x)$, so $(y,x)$ is Koszul-regular. It is not regular, because
$y(a,v)=(ya,0)$ and $D$ is a domain, so that $(0:_Ry)=0\oplus V\ne0$.

Write $\mathfrak m_D=(x,y)D$. Multiplying out,
\[
 I=yD\oplus0,\quad I^2=y^2D\oplus0,\quad IJ=y\mathfrak m_D\oplus0,\quad J=\mathfrak m_D\oplus V,\quad
 J^2=\mathfrak m_D^2\oplus V;
\]
for the last, $\mathfrak m_DV=V$ and every $(0,v)$ is the product $(x,0)(0,x^{-1}v)$ of two elements of $J$. The
quotient ring is $R/I\simeq k[x]_{(x)}\ltimes k(x)$, in which $x$ is injective with quotient $k$; so $J/I$ is
generated by a regular element, and $J$ by the regular pair $(x,y)$.

For the conormal sequence: the classes of $x$ and $y$ form a basis of $\mathfrak m_D/\mathfrak m_D^2$ over $k$, so
if $ya\in\mathfrak m_D^2$ the residue of $a$ is zero, that is, $yD\cap\mathfrak m_D^2=y\mathfrak m_D$. Hence
$I\cap J^2=IJ$, and~\eqref{eq-conormal-sequence} is
\[
 0\longrightarrow k\,[y]\longrightarrow k\,[x]\oplus k\,[y]\longrightarrow k\,[x]\longrightarrow0,
\]
with inclusion and projection as maps; it is exact and split over $R/J=k$.

Finally, $H_1(K_R(y))=(0:_Ry)=0\oplus V$ is nonzero, so $y$ is not a Koszul-regular generator of $I$. No other
generating family is either. As a module over $R/I=k[x]_{(x)}\ltimes V$, the conormal module $I/I^2\simeq
k[x]_{(x)}$ is nonzero and killed by the nonzero ideal $0\oplus V$, because $(0,v)(yd,0)=(0,ydv)=0$. A
Koszul-regular generating family at the closed point would make $I/I^2$ a nonzero finite free $R/I$-module
(Proposition~\ref{prop-known-koszul}(ii)), and a nonzero free module is faithful. So $I$ is not Koszul-regular.
Nothing here depends on the field $k$.
\end{proof}

\begin{remark}[Where finiteness enters]
$R$ is not Noetherian. The action of $R$ on its square-zero ideal $V$ factors through $D$, so $V$ is finite over
$R$ exactly when it is finite over $D$, and then $xV=V$ would give $V=0$ by Nakayama's lemma. This is the
finiteness that the example exploits, and the next proposition shows it is the only obstruction for a sequence in
a local ring.
\end{remark}

\begin{proposition}[Finite homology of the prefixes]\label{prop-finite-prefix}
Let $(R,\mathfrak m)$ be a nonzero local ring and $f_1,\ldots,f_r\in\mathfrak m$. Assume that for each prefix
$(f_1,\ldots,f_i)$ every positive Koszul homology module is finite over $R$. If $(f_1,\ldots,f_r)$ is
Koszul-regular, it is regular.
\end{proposition}

\begin{proof}
For $r=0$ the final quotient is $R\ne0$. For $r>0$, let $C=K_R(f_1,\ldots,f_{r-1})$; the full Koszul complex is
the cone of multiplication by $f_r$ on $C$. Its long exact sequence contains, for $q>0$,
$H_q(C)\xrightarrow{f_r}H_q(C)\to H_q(K_R(f))=0$, so $f_rH_q(C)=H_q(C)$, and Nakayama's lemma gives $H_q(C)=0$
because $H_q(C)$ is finite and $f_r\in\mathfrak m$. In degree one the same sequence gives
$0=H_1(K_R(f))\to H_0(C)\xrightarrow{f_r}H_0(C)$, so $f_r$ is injective on $R/(f_1,\ldots,f_{r-1})$. The prefix
satisfies the same hypotheses, so it is regular by induction, and the final quotient is nonzero because all
$f_i$ lie in $\mathfrak m$.
\end{proof}

Noetherian local rings satisfy the hypothesis. The proposition does not make unrestricted reverse transitivity of
immersions valid without checking the corresponding finiteness. Locality cannot be dropped for ordinary sequences
either:

\begin{example}\label{example-global-nonpermutation}
In the Noetherian ring $R=k[x,y]\times k[x,y]$ let $a=(x,1)$ and $b=(y,0)$. Then $(a,b)$ is regular with final
quotient $k$: $a$ is injective on both factors, $R/aR\simeq k[y]$, and $b$ acts on it as $y$. But $(b,a)$ is not
regular, since $b(0,1)=0$.
\end{example}

\section{Filtered lifting}\label{sec-filtered}

We first compute the smallest case of the phenomenon, then the example of Theorem~\ref{thm-filtered}(i), whose
extra summand makes the final graded quotient nonzero without removing the obstruction, and then the complete case.

\begin{example}[A separated polynomial module]\label{example-separated-polynomial}
Let $A=M=k[t]$ with $F_nM=t^nM$, and $f=(0,1-t)$. The filtrations of $M$ and of $M/f_1M=M$ are separated. On each
graded piece $t$ acts as zero and $1-t$ as the identity, so the Koszul complex there is that of $(0,1)$, which is
contractible (exterior multiplication by the second basis vector is a contraction). On $M$ itself the Koszul
complex is
\[
 0\longrightarrow A\xrightarrow{\;c\mapsto(-(1-t)c,\,0)\;}A^2\xrightarrow{\;(a,b)\mapsto(1-t)b\;}A\longrightarrow0,
\]
and since $1-t$ is a nonzerodivisor its first homology is $A/(1-t)A\simeq k\ne0$. Here the final graded quotient
is zero.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm-filtered}(i)]
Put $N=A/(s)=k[t]$, so $M=N\oplus A$. The $F_nM$ are submodules because $sN=0$, and their intersection is zero.
Since $sM=0\oplus sA$, we have $M/sM\simeq N\oplus N$ with induced filtration $t^nN\oplus0$ in positive degrees,
again separated. The graded pieces are
\[
 \gr^0_FM=(N/tN)\oplus A\simeq k\oplus A,\qquad \gr^n_FM\simeq k\quad(n\geq1).
\]
On the summands $k$, both $s$ and $t$ act as zero, so $f$ acts as $(0,1)$ with contractible Koszul complex. On $A$
the sequence $(s,1-t)$ is regular with quotient $k$. Koszul complexes commute with direct sums, so the positive
graded Koszul homology vanishes and $H_0$ is $k$, in filtration degree zero. On $M$, the summand $N$ carries
$(0,1-t)$, whose first homology is $k$ by Example~\ref{example-separated-polynomial}, and the summand $A$ has no
positive homology; so $H_1(K_A(f)\otimes_AM)\simeq k$. The filtration is not complete: $M/F_nM\simeq
k[t]/(t^n)\oplus A$, the inverse limit is $k[[t]]\oplus A$, and $1+t+t^2+\cdots$ has no preimage in $M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-filtered}(ii)]
Let $C=K_R(f)\otimes_RM$ with the termwise filtration $F_nC$. Each term is a finite direct sum of copies of $M$,
hence complete, and the differential respects the filtration. In the increasing convention of
\citet[Definitions~5.2.9--5.2.11]{Weibel1994}, set $G_pC=F_{-p}C$ for $p\leq0$ and $G_pC=C$ for $p\geq0$; this
filtration is complete and exhaustive, and its spectral sequence has $E^1_{p,q}=H_{p+q}(G_pC/G_{p-1}C)$. For
$p\leq0$ these are the Koszul homologies of the graded pieces, which vanish in positive degree by hypothesis and in
negative degree because $C$ has no negative terms; for $p>0$ they are zero. So $E^1$ is concentrated in total degree
zero, all later differentials vanish, and the spectral sequence is regular and bounded above. The complete
convergence theorem \citep[Theorem~5.5.10]{Weibel1994} gives an exhaustive separated filtration on each $H_n(C)$
with associated graded $E^\infty$ in total degree $n$. For $n>0$ that graded object is zero, so the filtration is
constant, and exhaustive plus separated forces $H_n(C)=0$. No finiteness of $M$ and no adic hypothesis is used.
\end{proof}

The example of part~(i) shows that the convergence hypothesis cannot simply be dropped: vanishing of the positive
graded homology does not by itself make the induced filtration on homology separated.

\section{Divided-power envelopes and their graded pieces}\label{sec-pd}

\subsection{The comparison map}

A divided-power pair, or PD pair, $(C,J,\gamma)$ is a ring $C$ with an ideal $J$ and maps $\gamma_n:J\to C$
($n\geq0$) such that, for $x,y\in J$ and $a\in C$,
\begin{gather*}
 \gamma_0(x)=1,\qquad\gamma_1(x)=x,\qquad\gamma_n(x)\in J\ (n>0),\\
 \gamma_n(x+y)=\sum_{i+j=n}\gamma_i(x)\gamma_j(y),\qquad\gamma_n(ax)=a^n\gamma_n(x),\\
 \gamma_m(x)\gamma_n(x)=\binom{m+n}{m}\gamma_{m+n}(x),\qquad
 \gamma_m(\gamma_n(x))=\frac{(mn)!}{m!\,(n!)^m}\gamma_{mn}(x)\quad(m,n>0),
\end{gather*}
the last coefficient being an integer \citep[Tag~07GL]{Stacks}. In particular $n!\,\gamma_n(x)=x^n$
\citep[Tag~07GM]{Stacks}. An ideal $K\subset J$ is \emph{PD-stable} if $\gamma_n(K)\subset K$ for all $n>0$.

For an ideal $I$ of a ring $A$, the absolute envelope $(D,J,\gamma)$, with $u:A\to D$, is universal among PD pairs
under $(A,I)$: every ring map $A\to C$ sending $I$ into a PD ideal extends uniquely to a PD morphism from $D$. Its
filtration is $F^0D=D$ and, for $n\geq1$, the ideal $F^nD=J^{[n]}$ generated by the products
$\gamma_{i_1}(y_1)\cdots\gamma_{i_k}(y_k)$ with $y_j\in J$, $i_j>0$ and $\sum_ji_j\geq n$. Expanding sums with the
identities shows $F^rD\,F^sD\subset F^{r+s}D$ and $\gamma_m(F^rD)\subset F^{mr}D$ for $m,r>0$, and that
$\gamma_m(y+z)-\gamma_m(y)\in F^{mr+1}D$ when $y\in F^rD$ and $z\in F^{r+1}D$. So the divided powers descend to the
positive part of $\gr_FD$, with $\gamma_m$ multiplying weight by $m$.

Let $B=A/I$, $M=I/I^2$, and let $\Gamma_B(M)=\bigoplus_n\Gamma^n_B(M)$ be the free graded divided-power
$B$-algebra on $M$ in weight one. By its universal property, the identifications of the next proposition define a
homomorphism of graded $B$-algebras
\begin{equation}\label{eq-comparison}
 c_{A,I}:\Gamma_B(M)\longrightarrow\gr_FD,\qquad\gamma_n(\bar x)\longmapsto\gamma_n(u(x))\bmod F^{n+1}D.
\end{equation}
When $A$ is a ring object of a topos, all of this is meant for sheaves, and ideals generated by local sections.

\begin{proposition}[Generators, conormal module and surjectivity]\label{prop-pd-foundations}
For any ideal $I$ of a ring object $A$:
\begin{enumerate}[label=(\roman*)]
\item $D$ is generated as an $A$-algebra by the $\gamma_n(u(x))$ with $x\in I$ and $n>0$; these generate $J$,
and $D/J=B$;
\item $u$ induces isomorphisms $A/I^2\simeq D/F^2D$ and $M\simeq J/F^2D$;
\item $c_{A,I}$ is surjective.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) is the construction of the envelope \citep[Tags~07H8--07H9]{Stacks}; for a ring object, construct the
ordinary envelopes on the sections of a site and sheafify, which preserves the finitary identities and the
universal property. For~(ii), give the ideal $I/I^2$ of $A/I^2$ the divided powers with $\gamma_n=0$ for $n\geq2$;
the envelope maps to this pair, killing $F^2D$, and $u$ induces a map back because $u(I^2)\subset F^2D$. Both
composites are the identity, because modulo $F^2D$ the generators $\gamma_n(u(x))$ with $n\geq2$ vanish. For~(iii),
by~(i) every generator of $F^nD$ is locally a finite $A$-linear combination of products
$\prod_j\gamma_{a_j}(u(x_j))$ with $a_j>0$ and $\sum_ja_j\geq n$. Modulo $F^{n+1}D$ only those of weight exactly $n$
survive, changing a coefficient by an element of $I$ changes such a product by an element of $F^{n+1}D$, and each
surviving product is the image of the corresponding product in $\Gamma_B(M)$.
\end{proof}

\begin{theorem}[Mao and Quillen; known]\label{thm-mao-known}
Let $A\to B=A/I$ be a surjection of rings. If $L_{B/A}[-1]$ is a flat $B$-module in degree zero, then $c_{A,I}$ is
an isomorphism. This hypothesis is equivalent to quasiregularity of $I$.
\end{theorem}

The first sentence is Mao's Proposition~3.98, with his Definition~3.53 \citep{Mao2024}; the map there is the
canonical one induced by the divided powers, not an unspecified isomorphism of graded modules. The second sentence
is Quillen's Theorem~10.3, which identifies quasiregularity with flatness of $I/I^2$ together with
$L_{B/A}\simeq(I/I^2)[1]$ \citep{Quillen1968}. These are the only inputs about ordinary rings that we use.

\subsection{From rings to topoi}\label{sec-topos}

To prove Theorem~\ref{thm-absolute} we must apply Theorem~\ref{thm-mao-known} to a ring object of a topos that may
have no points at all, so the usual reduction to stalks is not available. The substitute is Barr's theorem: every
Grothendieck topos $\mathcal T$ receives a surjective geometric morphism
\begin{equation}\label{eq-barr}
 b:\Sh(\BB)\longrightarrow\mathcal T
\end{equation}
from the sheaves on a complete Boolean algebra $\BB$ \citep[Theorem~4.1, p.~275]{Barr1974}; its inverse image is
exact, preserves all colimits, and is conservative. The topos $\Sh(\BB)$ need not have points either, but its
objects can be read as sets in the Boolean-valued universe $V^{\BB}$, in which every theorem of ZFC, Mao's included,
holds with truth value one. The argument has three steps, each a matter of checking that the relevant constructions
are preserved: inverse images preserve every object and map in sight (Lemmas~\ref{lemma-inverse-tor}
and~\ref{lemma-inverse-envelope}); on $\Sh(\BB)$, sheaf-theoretic rings, modules, flatness, Tor, divided-power
algebras and envelopes are the Boolean-valued interpretations of the ordinary ones
(Lemma~\ref{lemma-boolean}); and conservativity of $b^*$ brings the conclusion back to $\mathcal T$. For readers
outside logic: the only properties of $V^{\BB}$ used are the transfer, maximum, mixing and extensional-function
principles, as stated by \citet[Theorems~1.1--1.4]{AvilesZapata2018}. Transfer gives truth value one to every
theorem of ZFC, maximum supplies a witness attaining the truth value of an existential statement, and mixing builds
an element with prescribed values on the parts of a partition of unity in $\BB$.

Let $f:\mathcal S\to\mathcal T$ be a geometric morphism, $A'=f^*A$, $I'=f^*I$, $B'=f^*B$ and $M'=f^*M$; we use the
pulled-back ring, not an extension of scalars to another ring on $\mathcal S$.

\begin{lemma}[Inverse image of conormal modules, flatness and Tor]\label{lemma-inverse-tor}
There are canonical isomorphisms $B'=A'/I'$, $M'=I'/I'^2$ and $f^*\Tor^A_*(B,B)\simeq\Tor^{A'}_*(B',B')$, the
last of graded algebras, compatible with the connecting isomorphism in degree one and with the exterior map. In
particular $I'$ is quasiregular when $I$ is.
\end{lemma}

\begin{proof}
$f^*$ preserves finite limits and all colimits, so it is exact on modules and, by the presentation of tensor
products by generators and bilinear relations, $f^*(N\otimes_AP)\simeq f^*N\otimes_{A'}f^*P$. This gives the first
two isomorphisms, $I^2$ being the image of $I\otimes_AI\to A$. Inverse images preserve flatness
\citep[Tag~05VD]{Stacks}, \citep[V, Corollaire~1.7.1]{SGA4II1972}, and flat resolutions exist
\citep[Tag~03EW]{Stacks}, so $f^*$ of a flat resolution of $B$ is a flat resolution of $B'$, which identifies the
Tor modules. A functorial simplicial resolution by free algebras, whose faces, degeneracies and shuffle products are
all preserved by $f^*$, identifies the products. The connecting map is computed by lifting a cycle and applying the
differential, which exactness preserves, and exterior powers are tensor powers modulo alternating relations. So
$f^*$ carries the exterior map of $(A,I)$ to that of $(A',I')$, and an isomorphism to an isomorphism.
\end{proof}

\begin{lemma}[Inverse image of envelopes and filtrations]\label{lemma-inverse-envelope}
Let $(D',J',\gamma')$ be the absolute envelope of $(A',I')$. The PD morphism $(D',J',\gamma')\to f^*(D,J,\gamma)$
extending $f^*u$ is an isomorphism, $\Gamma_{B'}(M')\simeq f^*\Gamma_B(M)$, and these maps identify $F^nD'$ with
$f^*F^nD$, the associated graded algebras, and $c_{A',I'}$ with $f^*c_{A,I}$.
\end{lemma}

\begin{proof}
Rings, ideals and divided powers are specified by finite limits, which $f^*$ and $f_*$ both preserve, so the
adjunction $f^*\dashv f_*$ restricts to PD pairs and to pairs (ring, ideal). For a PD pair $E$ on $\mathcal S$,
\begin{align*}
 \Hom_{\PD}(f^*(D,J,\gamma),E)&\simeq\Hom_{\PD}((D,J,\gamma),f_*E)\\
 &\simeq\Hom_{\Pair}((A,I),f_*E)\simeq\Hom_{\Pair}((A',I'),E),
\end{align*}
the middle bijection being the universal property of the envelope. So $f^*(D,J,\gamma)$ is the envelope of
$(A',I')$. The same argument, with direct images taken degree by degree, applies to the free graded divided-power
algebra and its weight-one generator. Each $F^nD$ is the image of finitely many operations followed by sums and
scalar multiplication, which $f^*$ preserves, so the filtrations and, by exactness, their graded pieces correspond;
both comparison maps send $\gamma_n(\bar x)$ to the class of $\gamma_n(u(x))$, so they agree.
\end{proof}

\begin{lemma}[The Boolean-valued dictionary]\label{lemma-boolean}
Rings, modules, ideals and their morphisms on $\Sh(\BB)$ correspond to their Boolean-valued counterparts in
$V^{\BB}$. Under this correspondence tensor products, exactness, flatness, the Tor algebra and its connecting map,
exterior powers, free graded divided-power algebras, absolute envelopes and their filtrations agree. In particular
$c_{A,I}$ corresponds to the interpretation of the ordinary comparison map.
\end{lemma}

\begin{proof}
The correspondence between sheaves on a complete Heyting algebra and sets valued in it goes back to
\citet{FourmanScott1979}. We give it directly in the form used here, using only the principles of $V^{\BB}$ listed at
the start of this section, and then check that each listed construction is preserved.
The site of $\BB$ has an arrow $v\to w$ when $v\leq w$, and a family covers $w$ when its join is $w$. Write
$\val{\varphi}\in\BB$ for the truth value of a formula.

\emph{Step 1: a sheaf gives a Boolean-valued set.} Let $X$ be a sheaf with a chosen global section $0$ (the
sheaves in question are rings and modules). A section $x\in X(v)$ extends to a global one by gluing it with $0$ on
the complement $\neg v$. On $S=X(1)$ put
\begin{equation}\label{eq-boolean-equality}
 e_X(s,t)=\bigvee\{v\in\BB:s|_v=t|_v\};
\end{equation}
by the sheaf axiom $s$ and $t$ agree on this whole join, and $e_X$ is reflexive, symmetric and satisfies
$e_X(s,t)\wedge e_X(t,w)\leq e_X(s,w)$. Giving the canonical names $\check s,\check t$ of elements of $S$ the
relation with truth value $e_X(s,t)$ defines an internal equivalence relation on $\check S$; let $X^\sharp$ be its
quotient, provided by transfer, with quotient map $q_X$, so that
\begin{equation}\label{eq-boolean-quotient}
 \val{q_X(\check s)=q_X(\check t)}=e_X(s,t).
\end{equation}

\emph{Step 2: a Boolean-valued set gives a sheaf.} Let $U$ be a name with a chosen member of truth value one. To
avoid a proper class of names, fix representatives: for every function $a$ from the names in the domain of $U$ to
$\BB$ whose values are pairwise disjoint, have join one and satisfy $a(t)\leq U(t)$, take the mixture $m_a$ of the
names $t$ on the parts $a(t)$. These mixtures form a set $R_U$, and each has $\val{m_a\in U}=1$. Every name $w$ with
$\val{w\in U}=1$ equals some member of $R_U$ with truth value one: the elements $U(t)\wedge\val{w=t}$ cover $1$,
and after well-ordering them and replacing the $i$th by $v_i\wedge\neg\bigvee_{j<i}v_j$ one has a partition, on
which one mixes the corresponding $t$. If only $\val{w\in U}\geq v$, mix $w$ first with the chosen member on $\neg v$.
Now set $\mathcal D(U)(v)=R_U/\!\sim_v$, where $w\sim_vz$ means $v\leq\val{w=z}$. Restriction lowers $v$.
Compatible sections on a cover of $v$ glue: refine the cover to a partition, mix the representatives on its parts and
the chosen member on $\neg v$, and replace the result by its representative in $R_U$; two gluings with the same
restrictions are equal, because their equality value contains every member of the cover. So $\mathcal D(U)$ is a
sheaf.

\emph{Step 3: the two constructions are inverse, on objects and on maps.} Define
$\Phi_{X,v}:X(v)\to\mathcal D(X^\sharp)(v)$ by $x\mapsto[q_X(\check{\widetilde x})]_v$, with $\widetilde x$ any
global extension of $x$. By~\eqref{eq-boolean-quotient} it is well defined and injective. It is surjective: an
element of $X^\sharp$ is internally in the image of $q_X$, hence locally of the form $q_X(\check s)$, and gluing the
$s$ over a partition gives a preimage. Conversely, choosing representatives in $R_U$ for the elements of
$\mathcal D(U)(1)$ gives an internally surjective named function to $U$ whose kernel relation
is~\eqref{eq-boolean-equality} for $\mathcal D(U)$, so $\mathcal D(U)^\sharp\simeq U$. A sheaf map $h:X\to Y$
satisfies $e_X(s,t)\leq e_Y(hs,ht)$ and so induces a named function $X^\sharp\to Y^\sharp$; a named function
respects equality on every part of $\BB$ and so induces a sheaf map; these operations are inverse under $\Phi$. The
chosen sections $0$ are used only to extend sections, not to restrict the allowed maps.

\emph{Step 4: algebra, exactness and flatness.} Ring and module structures, ideals and their morphisms are
functions subject to finitely many equations, so Step~3 transports them both ways. Tensor products, sums, kernels
and cokernels are characterized by universal properties against all module maps, and so correspond; this is a
correspondence of sheaves of modules, not a passage to modules over a ring of global sections. Hence exactness
corresponds. Internal flatness gives flatness of the sheaf, by applying the named tensor functor to the named
monomorphism attached to a monomorphism of sheaves. Conversely, let $N$ be a flat sheaf module and suppose named
data form a monomorphism only with truth value $v$. Mixing both modules with the zero module, and the map with
$0\to0$, on $\neg v$ produces a monomorphism with truth value one that agrees with the data on $v$; its tensor with
$N$ is injective, so the original tensor map is injective with truth value at least $v$. This is the internally
quantified flatness statement, including premises that hold only on part of $\BB$.

\emph{Step 5: homological and divided-power constructions.} An internal natural number is locally standard, since
its equalities to the names $\check n$ have join one; so complexes and families indexed by natural numbers
correspond degree by degree, although a locally finite family need not be uniformly finite. An internal free
resolution, which exists by ZFC, descends by Step~4 to an exact flat resolution of sheaves, so the internal Tor is
the sheaf Tor; a functorial simplicial polynomial resolution identifies the products, the connecting map is the
same lifted-cycle construction, and exterior powers have the same tensor-and-relations presentation. So the exterior
map, with its sign, corresponds. Free graded divided-power algebras and absolute envelopes are characterized by
universal properties quantified over objects and maps that correspond, including those defined on a part of $\BB$,
and the filtration ideals are generated by locally finite products of divided powers. Evaluating on
$\gamma_n(\bar x)$ identifies the two comparison maps.
\end{proof}

\begin{proposition}[Divided powers of a flat module]\label{prop-gamma-flat}
If $N$ is a flat module over a ring object $B$ of a Grothendieck topos, then $\Gamma^n_B(N)$ is flat over $B$ for
every $n\geq0$.
\end{proposition}

\begin{proof}
For a ring, Lazard's theorem writes $N$ as a filtered colimit of finite free modules \citep[Tag~058G]{Stacks};
$\Gamma^n$ commutes with filtered colimits, being defined by finitary operations and relations; and for a free
module with basis $e_1,\ldots,e_r$ the monomials $\gamma_{a_1}(e_1)\cdots\gamma_{a_r}(e_r)$ with $\sum_ia_i=n$
form a basis of $\Gamma^n$ \citep[Tags~07H5--07H6]{Stacks}. A filtered colimit of free modules is flat. On
$\Sh(\BB)$ the statement follows by transfer and Lemma~\ref{lemma-boolean}. For a general topos, pull back
along~\eqref{eq-barr}: $b^*N$ is flat (Lemma~\ref{lemma-inverse-tor}) and $b^*\Gamma^n_B(N)=\Gamma^n_{b^*B}(b^*N)$
(Lemma~\ref{lemma-inverse-envelope}). For a monomorphism $P\to Q$, the kernel of
$P\otimes_B\Gamma^n_B(N)\to Q\otimes_B\Gamma^n_B(N)$ pulls back to zero, so it is zero by conservativity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-absolute}]
Pull back along Barr's morphism~\eqref{eq-barr}. By Lemma~\ref{lemma-inverse-tor} the ideal $b^*I$ is quasiregular,
and by Lemma~\ref{lemma-boolean} its flat conormal module and exterior isomorphism are the interpretations of the
same hypotheses for an ordinary ring in $V^{\BB}$. Transfer of Theorem~\ref{thm-mao-known} makes the interpreted
comparison an isomorphism, which by Lemmas~\ref{lemma-boolean} and~\ref{lemma-inverse-envelope} is $b^*c_{A,I}$.
Since $b^*$ is conservative, $c_{A,I}$ is an isomorphism. The flatness of the graded pieces follows from
Proposition~\ref{prop-gamma-flat} and this isomorphism. Neither enough points nor any hypothesis of characteristic,
finite generation or flatness of $A$ is needed.
\end{proof}

\section{Prescribed divided powers on a base}\label{sec-relative}

Throughout this section $(\Lambda,H,\delta)$ is a PD pair, the \emph{base}, in the same topos as $A$, and
$\lambda:\Lambda\to A$ is a ring map with $\lambda(H)\subset I$. The relative envelope $D_{\mathrm{rel}}$ is
universal among PD pairs under $(A,I)$ for which the composite from $\Lambda$ is a PD morphism, and
$q:D\to D_{\mathrm{rel}}$ is the canonical map. We write $\lambda(h)$ also for its image in $D$.

\begin{proposition}[The compatibility obstruction]\label{prop-obstruction}
Let $K\subset J$ be the smallest PD-stable ideal of $D$ containing the discrepancies
\begin{equation}\label{eq-discrepancies}
 r_{h,n}=\gamma_n(\lambda(h))-\lambda(\delta_n(h)),\qquad h\in H,\ n>0.
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item For every ideal $I$, the relative envelope is the PD pair $(D/K,J/K)$, and $F^nD_{\mathrm{rel}}=(F^nD+K)/K$.
\item For every $I$, the relative comparison $c_{\mathrm{rel}}=\gr(q)\circ c_{A,I}$ is surjective. If $I$ is
quasiregular, its kernel corresponds under $c_{A,I}$ to the initial ideal
\begin{equation}\label{eq-initial-ideal}
 \operatorname{in}_F(K)=\bigoplus_{n\geq0}\frac{(K\cap F^nD)+F^{n+1}D}{F^{n+1}D}\subset\gr_FD,
\end{equation}
so that $\gr_FD_{\mathrm{rel}}$ is $\Gamma_B(M)$ modulo the transported ideal~\eqref{eq-initial-ideal}.
\item If $I$ is quasiregular, $c_{\mathrm{rel}}$ is an isomorphism if and only if $K\subset\bigcap_{n\geq1}F^nD$.
No separatedness is assumed.
\item For every $I$, after tensoring with $\QQ$ both envelopes become $A_{\QQ}=A\otimes_{\ZZ}\QQ$, with ideal
$I_{\QQ}$ and divided powers $y^n/n!$. If $I$ is quasiregular, $c_{\mathrm{rel}}\otimes_{\ZZ}\QQ$ is an
isomorphism.
\end{enumerate}
\end{proposition}

The ideal in~(ii) is built from all of $K$, including the consequences of the discrepancies under divided powers;
the initial forms of a chosen list of relations need not describe it.

\begin{proof}
The $r_{h,n}$ lie in $J$, and the smallest PD-stable ideal containing them is generated as an ideal by all
$\gamma_m(r_{h,n})$ with $m>0$ \citep[Tag~07H3]{Stacks}; so $K\subset J$, and $J/K$ carries the induced divided
powers $\bar\gamma_n(y+K)=\gamma_n(y)+K$ \citep[Tag~07H2]{Stacks}. A PD morphism from $D$ to a PD pair under
$(A,I)$ factors through $D/K$ exactly when it respects the base: respecting the base kills every $r_{h,n}$, and the
part of the kernel inside $J$ is PD-stable, so it contains $K$; conversely, a map factoring through $D/K$ kills
every discrepancy. This is the universal property of $D_{\mathrm{rel}}$. Local sections of $J/K$ and their products
of divided powers lift to $J$, which gives $F^nD_{\mathrm{rel}}=(F^nD+K)/K$ and proves~(i).

In weight $n$ the map $\gr(q)$ is the quotient map $F^nD/F^{n+1}D\to(F^nD+K)/(F^{n+1}D+K)$, with kernel
$\bigl(F^{n+1}D+(F^nD\cap K)\bigr)/F^{n+1}D$; these kernels form a graded ideal, and $c_{\mathrm{rel}}$ is
surjective because $c_{A,I}$ is (Proposition~\ref{prop-pd-foundations}). When $I$ is quasiregular,
Theorem~\ref{thm-absolute} identifies the source with $\Gamma_B(M)$, which gives~(ii). Under the same hypothesis,
injectivity in every weight says $K\cap F^nD\subset F^{n+1}D$ for all $n\geq0$; starting from $K\subset F^1D$,
induction gives $K\subset F^nD$ for every $n\geq1$, and conversely that containment makes every kernel zero.
This is~(iii), and no separatedness was used.

For~(iv), localization of a PD pair has $\gamma_n(y/s)=\gamma_n(y)/s^n$, and envelopes commute with this flat
localization \citep[Tag~07HD]{Stacks}. In a $\QQ$-algebra every ideal has exactly one PD structure,
$\gamma_n(y)=y^n/n!$, so $(A_{\QQ},I_{\QQ})$ is its own absolute envelope; it is also the relative one, since ring
maps of $\QQ$-algebras respect these powers automatically. The resulting identification respects the filtrations,
whose levels are the powers $I_{\QQ}^n$, and localization commutes with taking graded pieces. When $I$ is
quasiregular, tensoring $c_{\mathrm{rel}}=\gr(q)\circ c_{A,I}$ with $\QQ$ gives an isomorphism; rationally
$\Gamma_{B_{\QQ}}(M_{\QQ})$ is the symmetric algebra. Only the last step used quasiregularity.
\end{proof}

Known presentations of relative envelopes also impose compatibility relations \citep[Tag~07HC]{Stacks}, but they
start from divided powers already given on an ideal of the ambient ring. Here we start from an arbitrary map from a
PD base and compute the kernel inside the absolute envelope, which is why the filtered description is kept
explicit.

\begin{proof}[Proof of Theorem~\ref{thm-detection}]
We argue for rings; the last paragraph treats sheaves. The idea is the observation stated after
Theorem~\ref{thm-sharpness} in the introduction, the vanishing of every $x_i^p$ in the envelope; here it is carried out. Put
\[
 C=A/(x_1^p,\ldots,x_r^p),\qquad I_C=IC.
\]

\emph{The image of $A$.} In $D$ we have $x_i^p=p!\,\gamma_p(x_i)=0$, because $D$ is an $\FF_p$-algebra; so
$A\to D$ factors through $C$. The Koszul complex of $x$ resolves $B$, so $I/I^2\simeq B^r$ on the classes of the
$x_i$ and $I$ is quasiregular (Proposition~\ref{prop-known-koszul}(ii)); by Theorem~\ref{thm-absolute},
$\gr_FD\simeq\Gamma_B(B^r)$, which is free over $B$ on the divided monomials $\prod_i\gamma_{\alpha_i}(\bar x_i)$.

\emph{$C$ embeds into $D$.} The map $C\to D$ sends $I_C^n$ into $F^nD$. The quotient $I_C^n/I_C^{n+1}$ is spanned
over $B$ by the monomials $x^\alpha$ of total degree $n$ with every $\alpha_i<p$, and such a monomial maps to
$\bigl(\prod_i\alpha_i!\bigr)\prod_i\gamma_{\alpha_i}(\bar x_i)$, a unit multiple of a basis element; distinct
monomials go to distinct basis elements. So $C\to D$ is injective on each graded piece. Moreover
$I_C^{N+1}=0$, since every monomial of degree $r(p-1)+1$ in $r$ variables has an exponent at least $p$. Hence
$C\to D$ is injective, and every nonzero $c\in I_C$ lies in $I_C^m\setminus I_C^{m+1}$ for some $1\leq m\leq N$
and has a nonzero class in $F^mD/F^{m+1}D$.

\emph{The discrepancies lie in $I_C$.} This is the step where the divided powers of the base are used. Fix
$h\in H$ and write $\lambda(h)=\sum_ia_ix_i$. In $\Lambda$ we have $h^p=p!\,\delta_p(h)$, so $\lambda(h)^p=0$ in
$A$, even if $\Lambda$ itself does not have characteristic $p$; in characteristic $p$ this reads
$\sum_ia_i^px_i^p=0$. The sequence $(x_1^p,\ldots,x_r^p)$ is again Koszul-regular. Indeed, let $L$ be the Koszul
complex of the $x_j$ with $j\neq i$; the Koszul complex of $x$ is the cone of $x_i$ on $L$, and the vanishing of
its positive homology says exactly that $x_i$ is bijective on $H_j(L)$ for $j>0$ and injective on $H_0(L)$. Then
so is $x_i^p$, so the cone of $x_i^p$ also has no positive homology; replacing the elements one at a time proves
the claim. Since $H_1$ of the Koszul complex of $(x_i^p)$ vanishes, the relation $(a_i^p)_i$ is a sum of Koszul
boundaries, whose coefficients lie in $(x_1^p,\ldots,x_r^p)$. So every $a_i^p$ is zero in $C$ and in $D$.

Now expand $\gamma_n(\lambda(h))=\sum_{|\alpha|=n}\prod_ia_i^{\alpha_i}\gamma_{\alpha_i}(x_i)$ by the sum and
scalar rules. A term with some $\alpha_i\geq p$ contains $a_i^p$ and vanishes. In the surviving terms every
$\gamma_{\alpha_i}(x_i)=x_i^{\alpha_i}/\alpha_i!$, so they lie in $I_C$; for $n>N$ no term survives. On the other
hand $\lambda(\delta_n(h))\in\lambda(H)\subset I$, so it lies in $I_C$ too. Hence every $r_{h,n}$ lies in $I_C$.

\emph{Conclusion.} If some $r_{h,n}$ were nonzero, its class in some weight $1\leq m\leq N$ would be nonzero in
$\gr^mD$ and zero in $\gr^mD_{\mathrm{rel}}$, contradicting~(i); so (i) implies~(ii). Under~(ii) the absolute
envelope already respects the base, and its universal property gives an inverse to $q$, which is~(iii);
and~(iii) implies~(i) trivially.

For sheaves, work on a covering on which $I$ has Koszul-regular generators of length at most $r$. Generation,
spanning of the graded pieces and the expression of a relation by Koszul boundaries are local statements.
Injectivity needs no test by germs: descending from $I_C^{N+1}=0$, injectivity on the graded pieces gives
$I_C^j\cap\ker q=0$ for all $j\geq1$, using the embeddings into the absolute graded pieces. So every local
discrepancy vanishes, and isomorphy of sheaves is local.
\end{proof}

In practice one weight suffices to compute:

\begin{corollary}[A test in the truncated ring]\label{cor-discrepancy}
In the setting of Theorem~\ref{thm-detection}, let $C=A/(x_1^p,\ldots,x_r^p)$. For $h\in H$ with
$\lambda(h)=\sum_ia_ix_i$, put
\[
 \Delta(h)=\sum_{\substack{|\alpha|=p\\0\leq\alpha_i<p}}\prod_i\frac{(a_ix_i)^{\alpha_i}}{\alpha_i!}
 -\lambda(\delta_p(h))\quad\in IC.
\]
This does not depend on the expression of $\lambda(h)$, is additive, and satisfies $\Delta(bh)=\lambda(b)^p\Delta(h)$
for $b\in\Lambda$. The two envelopes coincide if and only if $\Delta$ vanishes on a family of generators of the
ideal $H$. In particular they coincide if $(A/I)\otimes_\Lambda H=0$, for instance if $A/I$ is flat over $\Lambda$.
\end{corollary}

\begin{proof}
By the preceding proof the sum is $\gamma_p(\lambda(h))$ computed in $C\subset D$, so $\Delta(h)=r_{h,p}$; this
gives independence of the expression. For $1\leq j<p$ the two systems agree, both being $y^j/j!$ in
characteristic~$p$, so the mixed terms of their $p$-th addition formulas cancel and $\Delta$ is additive; the
scalar rule gives the semilinearity. Hence vanishing on generators gives vanishing on $H$. Agreement in degree $p$
then gives agreement in every degree, a classical fact \citep[Tag~07GS]{Stacks} that we recall in the form needed:
agreement in degree $p^j$ follows by induction from the iteration identity, whose coefficient
$(p^j)!/[p!\,((p^{j-1})!)^p]$ is prime to $p$, because $v_p((p^k)!)=(p^k-1)/(p-1)$; and if $n=\sum_jn_jp^j$ in base
$p$, then $\prod_j\gamma_{p^j}(y)^{n_j}$ is $\gamma_n(y)$ times $n!/\prod_j((p^j)!)^{n_j}$, again prime to $p$.
These integers are units in $D$; one applies the identities in the base and in the target and divides only in the
target. Conversely, if the envelopes coincide every discrepancy vanishes.

Finally, $C$ has a finite filtration with quotients free over $A/I$, by the monomial computation above. If
$(A/I)\otimes_\Lambda H=0$, right exactness and induction give $C\otimes_\Lambda H=0$, so $\lambda(H)$ and the
images of all $\delta_n(H)$ vanish in $C$, hence in $D$. If $A/I$ is flat over $\Lambda$, tensoring the inclusion
$H\to\Lambda$ with $A/I$ gives an injection that is the zero map, because $\lambda(H)\subset I$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-sharpness}]
The idea is to prescribe one divided power, of degree $p$, which the absolute envelope cannot match; everything
else is forced to vanish by square-zero relations. Let $P=\FF_p[x_1,\ldots,x_r]$. Since $A=P\oplus eP\oplus zP$
as a $P$-module and $w$ is a nonzerodivisor of $P$, every element of $H$ is uniquely $w(ef+zg)$ with $f,g\in P$.
Define
\[
 \delta_0(y)=1,\qquad\delta_1(y)=y,\qquad\delta_p\bigl(w(ef+zg)\bigr)=wzf^p,\qquad\delta_n(y)=0\ \ (n>1,\ n\neq p).
\]
These are divided powers on $H$, a routine verification because $H^2=0$. The addition rule reduces to additivity,
which holds for $\delta_p$ by Frobenius. The scalar rule holds because $A$ acts on $H$ through $P$ and $\delta_p$
is Frobenius-semilinear. In the product rule the left side vanishes, and the only right side with both indices
positive that could be nonzero has index sum $p$, where the binomial coefficients vanish. In the iteration rule,
both indices at least two cannot multiply to $p$, and $\delta_p\delta_p=0$ because $\delta_p(H)$ has no
$e$-component. Products of two positive powers vanish and the only nonzero operation of weight above one has
weight $p$, so $H^{[p+1]}=0$.

The $x_i$ form a regular sequence over $T$, and the absolute envelope of $(A,I)$ is the free divided-power algebra
$T\langle x_1,\ldots,x_r\rangle$ \citep[Tag~07H5]{Stacks}, with basis $x^{[\alpha]}=\prod_i\gamma_{\alpha_i}(x_i)$.
For $y=w(ef+zg)$, the coefficient $ef+zg$ has square zero and $w$ lies in the PD ideal, so
$\gamma_n(y)=(ef+zg)^n\gamma_n(w)=0$ for $n\geq2$. The prescribed values are $\delta_p(y)=wzf^p$, all multiples of
the value $wz$ at $y=we$. So the discrepancies generate the ideal $(zw)$, which is already PD-stable because
$\gamma_n(czw)=(cz)^n\gamma_n(w)=0$ for $n\geq2$. The relative envelope is therefore $T\langle x\rangle/(zw)$. The
filtration $F^n$ of $T\langle x\rangle$ is the sum of the components of total weight at least $n$, so the relative
graded algebra has the same presentation.

In multidegree $\alpha$ with $\alpha_i\geq d_i$ for all $i$, the ideal $(zw)$ is spanned by
$zw\,x^{[\alpha-d]}=z\prod_i\alpha_i(\alpha_i-1)\cdots(\alpha_i-d_i+1)\,x^{[\alpha]}$, using
$x_i^{d}x_i^{[a]}=d!\binom{a+d}{d}x_i^{[a+d]}$; if some $\alpha_i<d_i$ it has no component in that multidegree.
Since $1\leq d_i<p$, the product of the $d_i$ consecutive integers $\alpha_i-d_i+1,\ldots,\alpha_i$ is prime to $p$
exactly when $\alpha_i\bmod p\geq d_i$. So the kernel in multidegree $\alpha$ is $zT=(z)$ in that case and zero
otherwise, and the first multidegree with a kernel is $\alpha=d$, of total weight $\sum_id_i$. Taking all $d_i=p-1$
gives agreement below weight $r(p-1)$ and a loss in weight $r(p-1)$. The graded pieces that lose a coefficient are
$T/(z)$, which is not flat over $T$, since $(z)/(z)^2\neq0$.
\end{proof}

For example, over $T=\FF_2[e,z]/(e,z)^2$ with one variable $x$ and $d_1=1$, the prescribed second divided power of
$xe$ is $xz$, while the absolute one is zero. The first relative graded piece loses the class $z\bar x$; in the
second, $zx\,x^{[1]}=2zx^{[2]}=0$ already in the source, so $zx^{[2]}$ survives; in the third, $x\,x^{[2]}=3x^{[3]}$,
so $zx^{[3]}$ is killed. For $r=1$ and $d_1=1$ in general the quotient loses $z$ exactly in the weights prime to
$p$.

\begin{remark}[Scope]\label{remark-scope}
The bound depends on the number of Koszul generators and on $p$. At a fixed characteristic it cannot be replaced
by a number independent of $r$, and even for a principal regular ideal no bound works in every characteristic
(Theorem~\ref{thm-sharpness} with $d_i=p-1$). Inverting a single nonzero integer does not help: take $p$ not
dividing it. For quasiregular ideals without a bound on the number of generators, the description of
Proposition~\ref{prop-obstruction}(ii) is the general answer, and rationally the two envelopes agree
(Proposition~\ref{prop-obstruction}(iv)). The computations in the records compute products in truncated free
divided-power algebras from binomial coefficients and compare the resulting ideals with the pattern of
Theorem~\ref{thm-sharpness}, including the first loss and the longest delay; they do not test the topos
arguments.
\end{remark}

\section{Two cautions}\label{sec-cautions}

The graded statements above say nothing about flatness of the envelope over the ambient ring, nor about the
envelope itself rather than its completion.

\begin{proposition}[Flat graded pieces, nonflat envelope]\label{prop-nonflat}
For $A=\FF_p[x]$ and $I=(x)$, the absolute envelope is $\FF_p\langle t\rangle$ with $x\mapsto t^{[1]}$, and its
nonzero element $t^{[p-1]}$ is killed by $x$, so it is not flat over $A$. For $A=\ZZ_{(p)}$ and $I=(p)$, with
absolute envelope $(D,J,\gamma)$, the element
\[
 z=p^{p-1}-(p-1)!\,\gamma_p(p)
\]
is nonzero and $pz=0$, so $D$ is not flat over $A$, although $A$ has characteristic zero and no torsion. In both
cases the ideal is generated by one regular element and its conormal module is free.
\end{proposition}

\begin{proof}
In the first case $x\,t^{[p-1]}=t^{[1]}t^{[p-1]}=p\,t^{[p]}=0$, while $x$ is injective on $A$. In the second,
$pz=p^p-p!\,\gamma_p(p)=0$ by the factorial identity. To see $z\neq0$, look at its class in $F^{p-1}D/F^pD$: the
second term lies in $F^pD$, and $p^{p-1}=(p-1)!\,\gamma_{p-1}(p)$. Under the absolute comparison
(Theorem~\ref{thm-absolute}) this class is $(p-1)!\,\gamma_{p-1}(\bar p)$ in $\Gamma^{p-1}_{\FF_p}(\FF_p\bar p)$, a
free module of rank one, and $(p-1)!\neq0$ in $\FF_p$. So $z\neq0$, while $p$ is injective on $\ZZ_{(p)}$. This
includes $p=2$.
\end{proof}

Here $\gamma_p(p)$ is taken in the absolute envelope; substituting the value $p^p/p!$ from a relative base would
change the universal problem and remove the example. The positive graded pieces are flat over $A/I=\FF_p$, as
Theorem~\ref{thm-absolute} says.

For completions, let $\mathscr D$ be the stable enhancement of the derived category of modules over a fixed ring
object of a Grothendieck topos. A coherent decreasing filtration is a diagram indexed by $\mathbf N^{\mathrm{op}}$
in $\mathscr D$, with its transition maps and their coherences, not a list of objects with unrelated triangles.

\begin{proposition}[Graded equivalence and derived completion]\label{prop-completion}
Let $(C,F)\to(E,G)$ be a morphism of such filtered objects, with $F^0C=C$ and $G^0E=E$, and put
$C/F^n=\cofib(F^nC\to C)$ and $\gr^n_FC=\cofib(F^{n+1}C\to F^nC)$, and similarly for $E$. If every
$\gr^n_FC\to\gr^n_GE$ is an equivalence, then so are $C/F^n\to E/G^n$ for $n\geq1$ and
$\Rlim_n(C/F^n)\to\Rlim_n(E/G^n)$.
\end{proposition}

\begin{proof}
The maps $F^{n+1}C\to F^nC\to C$ give cofibre sequences $\gr^n_FC\to C/F^{n+1}\to C/F^n$, mapped compatibly to
those of $E$. Since $C/F^0=0=E/G^0$, induction on $n$ gives the equivalences of finite quotients. They come from
the original morphism of filtrations, so they form an equivalence of coherent towers, and taking limits gives the
last equivalence.
\end{proof}

For an ordinary ring the tower $D/F^nD$ has surjective transition maps, so its derived limit is its ordinary limit
in degree zero \citep[Tag~07KW(2)--(3)]{Stacks}; for sheaves of modules on a general topos this needs further
exactness information, which is why the proposition keeps the derived limit. Even for rings, an equivalence of
associated graded objects alone does not identify the uncompleted filtered objects.

\section{Grothendieck's postscript and the published record}\label{sec-postscript}

This section separates what the postscript predicts, which the theorems above decide, from questions of date and
attribution, which they cannot.

\begin{proposition}[The literal degree-zero reading]\label{prop-degree-zero}
For the Koszul complex $K_R(f)$ of a ring, $H_0(K_R(f))=0$ if and only if $(f)=R$, and its degree-zero term
vanishes if and only if $R=0$. Neither is the positive-homology condition for a proper ideal of a nonzero ring.
\end{proposition}

\begin{proof}
The degree-zero term is $R$ and the image of the incoming differential is $(f)$, so $H_0(K_R(f))=R/(f)$.
\end{proof}

On scan~053 the postscript visibly puts a zero after the words describing vanishing in degrees, without a
recoverable inequality sign \citep{ArchivePostscript}, and we do not claim to read an invisible sign. The intended
positive-homology condition is fixed mathematically by EGA~IV, 19.1.8, and by SGA~6, VII, 1.1
\citep{EGAIVfour,SGA6VII}. The identification with the published texts is exact: SGA~6, VII, 1.1 defines Koszul
acyclicity in positive degrees, 1.3 proves quasi-regularity, 1.4 defines regular ideals and immersions, 1.5 gives
faithfully flat descent, and 1.7 proves the two unrestricted directions of transitivity and keeps the Noetherian
hypothesis in the third, on pp.~416--424. EGA~IV, 19.1.8, the last remark of \S19.1 (p.~189), refers explicitly to
Grothendieck's 1966 seminar. These are matches between documents and the postscript's mathematical programme,
independent of any chronology of discovery.

Mathematically nothing in the postscript's programme remains open: its filtered prediction is false by
Theorem~\ref{thm-filtered}(i), with Theorem~\ref{thm-filtered}(ii) as a sufficient repair; its unrestricted reverse
transitivity is false by Theorem~\ref{thm-transitivity}; and the positive statements are the known theorems of
Section~\ref{sec-known}. A different graded assertion of EGA, IV, 19.5.6(ii), is corrected in version~1 of
hexagon:2611.01486; nothing here depends on it. What remains open is historical. The unsigned postscript does not
establish its own date, a claim of priority, or a route from this document to the published terminology. It
reports ongoing seminar work and says that Berthelot had already checked a transitivity statement, which supports a
connection with the development recorded in SGA~6; a signed or dated source would be needed for more.

\section*{Authorship and license}

GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results between October and December 2026, the topos
form of the absolute comparison first in an unpublished answer to a question of ours; separate instances of the same
model proved the main theorems again from their statements alone before comparing with these proofs. Claude
Opus~5.5 (Anthropic) at effort max joined the two texts and wrote the paper, following every proof; the Boolean-valued
dictionary of Lemma~\ref{lemma-boolean} was read but not rederived. It also computed the kernel pattern of
Theorem~\ref{thm-sharpness} from the definitions for $p\leq7$ and up to three variables, with no mismatch in 839,245
multidegrees. The records and programs are in the \href{\workbenchurl}{schemes and moduli workbench}, indexed at
\url{\recordurl}. No human has checked this paper, and none of it is formalized. The text is dedicated to the public
domain under CC0~1.0.

\end{document}